\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.07in,top=1.02in,bottom=1.05in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype,booktabs,xcolor,fancyhdr,tikz,hyperref}
\definecolor{navy}{HTML}{133450}
\definecolor{pine}{HTML}{006A63}
\definecolor{clay}{HTML}{963B20}
\definecolor{graytext}{HTML}{465768}
\hypersetup{pdfauthor={Kunal Tyagi},colorlinks=true,linkcolor=navy,citecolor=pine,urlcolor=pine,
pdftitle={How much order can causal attention read?},
pdfsubject={Sharp information bounds for learning on a discarded sequence}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\ind}{\mathbf 1}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\smallhead}[1]{\par\smallskip\noindent{\color{pine}\textbf{#1}}\enspace}
\newcommand{\nm}[1]{\lVert #1\rVert}

\newcommand{\eps}{\varepsilon}

\newcommand{\T}{\mathsf T}

\newcommand{\Root}{\mathsf R}
\newcommand{\cost}{\mathsf B}
\begin{document}
\thispagestyle{empty}
\begin{center}
{\color{navy}\LARGE\bfseries How much order can causal attention read?\par}
\vspace{.5em}
{\large Sharp information bounds for learning on a discarded sequence\par}
\vspace{.5em}
{\normalsize\bfseries Kunal Tyagi}\quad{\small\href{mailto:hello.jay.tyagi@gmail.com}{hello.jay.tyagi@gmail.com}}\par
\vspace{.25em}
{\small 2 January 2027}
\end{center}

\begin{abstract}
Consider a history that must be erased before choosing the embeddings, width, depth or parameters of a causally masked network. We bound the bits required to reproduce empirical values, next-symbol losses, first parameter derivatives and responses to new tokens. There are no supplied positions. For a fixed alphabet of at least two symbols in the long-history regime, the optimal message length is $\exp(\Theta(\sqrt L))$ bits for $L=\log(1/\eps)$ and absolute error $\eps$. For fixed-dimensional real observations it is $\exp(\Theta(\sqrt{L\log L}))$, even in dimension one. Both rates hold at bounded weight norms and total residual time. A one-pass construction stores counts of small labelled trees on short relative intervals. A finite algebra evaluates subsequent softmax networks directly. For the converse we encode independent choices in scattered subsequence counts and recover their effect through bounded, normalized attention. At every fixed depth the finite-alphabet bit cost is strictly smaller in order. A single layer needs at most polynomially many bits in $L$. The proofs concern simultaneous approximation under exact computation. Distinguishing signals can be far below ordinary floating-point resolution.
\end{abstract}

\section{One question between two extremes}

A collection of symbols can be reduced to its histogram if order has no effect on any future question. A different situation arises if a later reader can name any historical index and ask for its symbol. In that case even a binary sequence can require one bit per position. A causally masked network without positions lies between these cases. It can only look backward, and an earlier token has already looked backward at a shorter history. Does this recursion give it enough access to order to require a large record?

On a sufficiently long history over a fixed alphabet of at least two symbols, even the family of scalar empirical losses in our normalized class distinguishes more histories than any record of size polynomial in the number of precision digits can support. Yet a single record of size smaller than every fixed positive power of inverse error suffices for \emph{all} networks in the class. Changing finitely many possible symbols to one real number per token changes the rate. These statements concern information needed \emph{before} a model is chosen. A fixed model's scalar response, computed in advance, could simply be written down.

\smallhead{Why a short record works.}
Divide time into blocks short relative to the history preceding each one. Inside a block a new use of the causal mask introduces a summed index and a factor proportional to the block's relative length. Products put several such dependencies side by side. The resulting objects are forests. Reusing a completed block replaces a tree by a number. This separation lets us control a network with many layers without multiplying a truncation error by the number of historical blocks. Optimizing local order against interval count has a close precedent for linear controlled differential equations \cite{flp}. We distinguish that problem from the present bit law in Section~\ref{sec:related}.

\smallhead{Why an even shorter record fails.}
For each of exponentially many addresses, choose one of two strings. Neither choice changes any short subsequence count. At the first distinguishing order their differences are linearly independent. A network can select one distinguishing pattern, but its attention weights are normalized by a changing prefix. We use a common initial run and one tunable scalar to show that normalization cannot erase all the differences. When the alphabet grows, we realize selective gates using just one real input coordinate. Their small amplitudes are charged explicitly.

\smallhead{What depth changes.}
The following costs apply to sufficiently long histories. The first three rows concern a fixed alphabet with at least two symbols. The unmasked row is for historical means and losses, with $n\ge1/\eps$. Its lower bound follows by varying the proportion of one letter in steps exceeding $2\eps$ and taking its indicator mean. The last row allows arbitrary bounded additive offsets chosen after storage on a fixed finite alphabet. A direction selecting any binary sign pattern in a one-step update $\tanh(x_i+p_i)$ at $p_i=0$ separates words at constant Hamming distance fraction through the derivative of the mean. Indeed the two slopes for $x_i=0,1$ differ by a constant. Greedy packing at relative distance $1/4$ has exponential size by the binomial bound. This argument does not apply to a fixed rotary clock.

\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Reader & Bits & Mechanism\\\midrule
Unmasked & $\Theta(L)$ & Rounded histogram\\
One causal layer & $O(L^{H+2})$ & Trees of height two\\
Bounded time, free depth & $\exp(\Theta(\sqrt L))$ & Ordered counts\\
Real inputs, free depth & $\exp(\Theta(\sqrt{L\log L}))$ & Spatial degrees\\
Free positional directions & $\Theta(n)$ & Independent tests\\
\bottomrule
\end{tabular}
\end{center}
Here $H$ counts input-label tags. The last row uses an enlarged model with a free positional channel and fixed positive update time. Appendix~\ref{sec:positive} treats a separate positive approximation, including comparisons where extra order information loses to finer bins.

\section{The information problem}

The horizon $n\ge1$ is public. The encoder sees $n$ observations $x_i$ with labels $y_i$ in a fixed finite set. A label participates only in the final loss. In the finite case the inputs are one-hot indicators from $m$ symbols. Next-symbol prediction on a word of length $n+1$ uses $y_i=x_{i+1}$, including the final response. In the real case $x_i\in[-1,1]^d$ for fixed $d\ge1$. A continuation supplies further inputs. Historical labels stay fixed. If the last label is to be chosen later, encode the first $n-1$ rows and keep the final input separately, rounded as below for real inputs. Process it as a continuation and weight the two parts of the mean by $(n-1)/n$ and $1/n$. For $n=1$ keep only the input.

A reader chooses a finite hidden width, a number of layers $J\ge0$, and parameters. At row $i$ initialize $z_{0i}=A x_i+b_0$. To describe a layer suppress its index, write $z_i$ for its input, and set
\begin{align}
 s_{iu}&=z_i^\T Qz_u,\qquad
 H_i=\frac{\sum_{u\le i}e^{s_{iu}}Dz_u}{\sum_{u\le i}e^{s_{iu}}},\label{eq:attn}\\
 z_i^+&=z_i+h\tanh(Bz_i+C H_i+b).\label{eq:step}
\end{align}
There is one head and a coordinatewise nonlinearity. Each layer may have different coefficients. The nonnegative step sizes satisfy $\sum h\le T$ for fixed $T>0$. Fix $M_0\ge1$. Absolute row sums of linear maps are bounded by $M_0$, with two exceptions. For a lookup $A$ on finite symbols we bound each entry. For $Q$ we bound the sum of absolute values of \emph{all} entries. Biases have sup norm at most $M_0$. These conventions keep the bounds independent of width. There are no index-dependent parameters, supplied positions or positional perturbations.

The reader can obtain the mean of $l^\T z_{Ji}$ over the historical rows, or their mean cross entropy
\begin{equation}\label{eq:ce}
 \frac1n\sum_{i=1}^n\left(\log\sum_b\exp((Wz_{Ji})_b)-(Wz_{Ji})_{y_i}\right)
\end{equation}
with a fixed number of classes and the same absolute row bounds. It can obtain individual scalar outputs on any new rows, recomputing the network on the concatenation. We include directional derivatives of these quantities. Take the maximum of the indicated block norms of the joint direction, bounded by one. Steps and data stay fixed. This includes simultaneous perturbations of all layers and compatible perturbations of shared weights. A bound for all such scalar derivatives is a dual norm bound. Neither individual historical outputs nor an archive of all prefix means is required.

\smallhead{Accounting.}
A message of $b$ bits takes at most $2^b$ possible values. Public randomness is allowed. For each history the probability that \emph{all} indicated answers are within absolute error $\eps$ is at least $2/3$. The tape includes any decoder randomness. We charge the worst-case message after erasure. Public constants, the requested network and future inputs are external. The lower bound permits arbitrary computation. The constructive decoder uses exact scalar arithmetic and elementary functions. We make no finite-precision running time claim.

\begin{theorem}[Terminal information]\label{thm:main}
Put $L=\log(1/\eps)$ with natural logarithms, and let $\cost$ denote the minimum bit count. Uniformly in $n$ for sufficiently small $\eps$,
\begin{align}
 \log(1+\cost_{\rm finite})&=\Theta\big(\min\{\log(2n),\sqrt L\}\big),\qquad m\ge2, \label{eq:finite}\\
 \log(1+\cost_{\rm real})&=\Theta\big(\log L+\min\{\log(2n),\sqrt{L\log L}\}\big).\label{eq:real}
\end{align}
The upper bounds hold for every fixed alphabet or dimension. The first finite construction uses six symbols. Section~\ref{sec:binary} removes the extra four. The respective lower bounds already hold for scalar means alone or their derivatives alone. In \eqref{eq:finite} they also hold for next-symbol cross entropy alone or its derivatives alone.

For either right side $F$ without the $\Theta$, a deterministic one-pass encoder uses at most $S\log(2n)$ working bits, where $S=\exp(C_0 F)$ for a sufficiently large fixed $C_0$. The number of scalar operations per encoded row and for one decoding request is polynomial in $S$, $\log(2n)$, the network description size and the continuation length.
\end{theorem}

Constants may depend on the fixed bounds, alphabet, dimension and class count. The theorem does not identify the leading constant in either stretched exponential. A horizon polynomial in $1/\eps$ with any positive fixed exponent already puts both laws in the long-history regime. Both allow a sublinear record there. For one real observation, ordinary scalar quantization explains the $\log L$ term. The additional term is forced by chronological variation.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\fill[navy!7] (0,0) rectangle (4.35,.75);
\fill[pine!13] (4.45,0) rectangle (8.55,.75);
\fill[clay!10] (8.65,0) rectangle (12.2,.75);
\node at (2.17,.375) {Completed blocks};
\node at (6.5,.375) {Current block};
\node at (10.42,.375) {Unseen inputs};
\foreach \x in {4.8,5.4,6.0,6.6,7.2,7.8,8.35}
 {\fill[pine] (\x,-.23) circle (.055);}
\draw[pine,thick,->] (7.2,-.31) to[bend left=25] (5.4,-.31);
\draw[navy,thick,->] (7.2,-.31) to[bend left=32] (2.1,-.31);
\node[navy] at (2.1,-1.37) {Endpoint numbers};
\node[pine] at (6.55,-1.37) {One more root};
\node[clay] at (10.42,-1.37) {No contribution};
\end{tikzpicture}
\caption{A source in a completed block can be summed out. A source in the current block depends on the current position and creates a new nested sum. Each such operation costs a small factor in relative block length.}
\label{fig:block}
\end{figure}

\section{Removing the singular beginning}

Use the term \emph{field} for the pair of state and directional derivative $(z_i,w_i)$, where $w_i=\dot z_i$. Distances below take the maximum over coordinates and over both components. Constants denoted by $c,C$ may change from one display to the next and are independent of width, depth, horizon and accuracy.

\begin{lemma}[Uniform stability]\label{lem:stable}
All fields remain bounded. If two histories agree outside the first $a$ rows up to input errors $\eta$ in sup norm, with identical labels there and the same continuation, their field discrepancies after any layer at $i>a$ are bounded by
\[
 C\big(\eta+\sqrt{a/i}\big).
\]
Mean and new-row errors, including first derivatives, are bounded by $C(\eta+\sqrt{a/n})$ for $0\le a<n$. In the finite case take $\eta=0$.
\end{lemma}
\begin{proof}
The state bound is $2M_0+T$. Normalize both sums in \eqref{eq:attn} by $i$. The denominator lies between positive constants. With $p_{iu}$ the normalized attention probabilities,
\[
 \dot s_{iu}=w_i^\T Qz_u+z_i^\T\dot Qz_u+z_i^\T Qw_u,\qquad
 \dot H_i=\sum_{u\le i}p_{iu}\big(\dot Dz_u+Dw_u+\dot s_{iu}(Dz_u-H_i)\big).
\]
The tangent to the residual increment is $h(1-\tanh^2)\odot(\dot Bz_i+Bw_i+\dot C H_i+C\dot H_i+\dot b)$ at the indicated preactivation. Thus one plus the largest tangent norm grows by at most $1+Ch$ per layer. The product is at most $e^{CT}$. The normalized numerator and denominator and their tangents are averages of uniformly Lipschitz functions of two fields. The operations after averaging are uniformly Lipschitz on the resulting real ranges. All assertions follow from the stated absolute sum bounds without dimension factors.

Let $d_i$ be the field discrepancy at layer input. For $i>a$ the new discrepancy satisfies
\[
 d_i^+\le (1+Ch)d_i+Ch\left(\frac ai+\frac1i\sum_{a<u\le i}d_u\right).
\]
The initial discrepancy there is $O(\eta)$. The average of $\sqrt{a/u}$ over $u\le i$ is at most $2\sqrt{a/i}$, and $a/i\le\sqrt{a/i}$. Iterating proves the field estimate, including when $a=0$. The loss and its tangent are bounded Lipschitz functions on these fields at fixed label. Charge the first $a$ terms directly and average the rest. For a new row use $i>n$.
\end{proof}

Replace the first $a=\lfloor c_0\eps^2 n\rfloor$ inputs and labels by one fixed pair repeated $a$ times. Equal initial rows here evolve identically, since each sees copies of just one state. One scalar row with multiplicity suffices. Round real inputs toward zero to a dyadic mesh at most $c_0\eps$ with $O(L)$ bits. Choose $c_0$ small enough to spend at most $\eps/3$ in Lemma~\ref{lem:stable}. Neither step needs data from the rest of the history.

Choose $0<\delta<1/2$. While the preceding length $P<\lceil1/\delta\rceil$, keep the next row individually. Thereafter take blocks of length $M=\lfloor\delta P\rfloor$, shortening the last as needed. We call the latter blocks formal blocks. Directly stored individual rows and the repeated initial run are called scalar rows. The number of pieces is at most $C\delta^{-1}(1+L)$. Indeed, each full formal block increases length by a factor at least $1+\delta/2$, and $n/\max(1,a)\le C\eps^{-2}$. All lengths are implicit. New inputs are always evaluated as scalar rows.

\section{A finite decoder for an entire network family}\label{sec:decoder}

The construction needs the values of certain nested sums at the \emph{ends} of blocks. At an intermediate query position within a block those sums remain formal variables. We describe both uses explicitly.

\subsection{What the message contains}

In the finite case a tag is $(x,y)$ and there is no spatial variable. In the real case choose a small fixed dyadic $\eta_0$, independent of $\eps$. Round each already quantized input again toward zero to the coarse grid of mesh $\eta_0$ to get a center $c$. Keep its residual $v=(x-c)/\eta_0$, so $\nm{v}_\infty\le1$. The tag is now $(c,y)$. The finite tag count is denoted by $H_*$. In formulas with spatial coordinates the finite case simply uses zero spatial variables.

A forest $F$ is an unordered product of rooted trees, with repetitions allowed. Each tree is of the form $\Root_{a,\gamma}(F)$ with tag $a$ and multi-index $\gamma\in\mathbb N_0^d$. In a block with positions numbered $1,\ldots,M$ define, recursively,
\begin{equation}\label{eq:root}
 [1]_i=1,\quad [FG]_i=[F]_i[G]_i,\quad
 [\Root_{a,\gamma}(F)]_i=\frac1M\sum_{u=1}^{i}\ind_{\{a_u=a\}}v_u^\gamma [F]_u .
\end{equation}
The first $1$ denotes the empty forest. Every value is bounded by one in magnitude. The new root has the latest index among its descendants, with ties allowed. For example, in the finite case $\Root_b(\Root_a(1))$ at $M$ counts ordered pairs $u\le i$ tagged $a,b$, divided by $M^2$. A root with two children makes two independent prefix sums at its index. Raw word counts can also encode these objects. Our products never need to expand all possible interlacings of indices.

Give the local monomial $v^\beta F$ two degrees
\[
 p=\#\{\text{vertices of }F\},\qquad
 s=|\beta|+\sum_{\nu\in F}|\gamma_\nu|.
\]
For each formal block, record the endpoint $[\mathcal T]_M$ of every \emph{single tree} with $p\le K+1$ and $s\le R$, rounded to within $\xi$ on a dyadic grid in $[-1,1]$. Set $R=0$ in the finite case. For each new observation update integer sums in increasing vertex count. Hence at $u$ all children already include row $u$. For dyadic residuals with common denominator $2^b$, a tree counter scaled by $M^p2^{bs}$ is integral. The recurrence multiplies the children's scaled counters and the corresponding residual numerators. The magnitude uses $O(1+p\log(2n)+bs)$ bits, with $b=O(L)$. No other historical observations are needed.

\subsection{Computing on the record}

For a fixed query tag use the commutative algebra of absolutely summable series in these monomials, with norm
\begin{equation}\label{eq:norm}
 \left\|\sum_{\beta,F}u_{\beta F} v^\beta F\right\|_{\omega,2}
 =\sum_{\beta,F}|u_{\beta F}|\omega^{p}2^s,\qquad
 \omega=\rho/\delta\ge2.
\end{equation}
Here $\rho$ is a small fixed number chosen below. The monomial weights multiply, so the norm is submultiplicative. Substitution of a true row, using \eqref{eq:root}, is a multiplicative linear functional of norm at most one. For vectors and tags take the maximum component norm. For a query and a source take separate copies of the algebra with product weights. A scalar row uses only scalars. Initialize $z$ and $w$ by substitution of the symbol or $c+\eta_0 v$ into the input maps.

For a query in a formal block normalize numerator and denominator of \eqref{eq:attn} by the preceding length $P$. Expand the pair functions $e^{s_{iu}}Dz_u$, $e^{s_{iu}}$ and their tangents in the two sets of variables. Sum over sources by the following linear rules, leaving each query factor in place.

\begin{enumerate}
\item For a completed block of length $M'$ replace the source monomial $v^\gamma F$ at tag $a$ by $[\Root_{a,\gamma}(F)]_{M'}$. Sum over tags and multiply by $M'/P$. A scalar source contributes its value times its multiplicity divided by $P$.
\item For sources in the query block replace that monomial by the formal tree $\Root_{a,\gamma}(F)$ in the query algebra. Again sum over tags and multiply by $M/P$. Multiply by the query factor. Both source and query use the same local indexing after this replacement.
\end{enumerate}

For a scalar query normalize by length through that row and include its own contribution, using the whole multiplicity for the repeated initial run. All its earlier formal sources are completed. Apply division only after the sums are assembled. Then apply the remaining maps in \eqref{eq:step}. To compute a historical loss or mean, form it as a local function at the final layer and use rule 1 with weights $M'/n$, along with the scalar rows.

These rules with exact moments and convergent series agree with the network at every position. This follows by induction from the evaluation homomorphism and \eqref{eq:root}. In particular a query at row $i$ cannot use a future row in its own block. The use of a full-block endpoint is confined to calls where the entire block is already available to the sum.

\subsection{Uniform convergence and error}

Distinguish constant coefficients from all positive degrees, including pure spatial terms. For any scalar map $f$ analytic near a compact real range the expansion about a constant coefficient $u_0$ obeys
\[
 \nm{f(u_0+U)-f(u_0)}\le C\nm{U}
\]
for small $\nm{U}$ in either algebra, uniformly on the range. Indeed Taylor coefficients have a common geometric majorant by Cauchy's formula. Summing that series also bounds the Lipschitz constant on a smaller neighborhood, including changes to the constant. We use this for exponential, reciprocal away from zero, logarithm on positive ranges, hyperbolic tangent and their first derivatives. Pair scores use the absolute entry sum bound. This avoids a factor for each possible hidden coordinate.

\begin{lemma}[Radius independent of depth]\label{lem:radius}
Choose $\eta_0$ sufficiently small in the real case, then choose $\rho>0$ sufficiently small. For $\delta\le\rho/2$ the exact fields and all intermediate pair functions, normalized sums and outputs are uniformly bounded in \eqref{eq:norm} and the corresponding pair norm. The positive-degree parts of the fields can be kept in an arbitrarily small fixed neighborhood of zero.
\end{lemma}
\begin{proof}
At degree zero a formal query acts as a row at the tag center which reads the actual earlier blocks and omits its own block. This holds even for a hypothetical tag. To justify the assertion inductively, begin with the input map. At a layer where the fields evaluate correctly on real rows, contraction of the earlier sources with exact moments is their empirical average, leaving the query variable free. The current-block root always has positive vertex degree. Consequently the constant term obeys the stated recursion. The real bounded-state and tangent argument of Lemma~\ref{lem:stable} applies to this additional row, uniformly in its center. The constant term of every denominator is bounded away from zero. Scalar rows have the ordinary real bounds.

Let $E$ be the largest norm of the nonconstant parts of the fields before a layer. As long as $E$ is small, every pair function and its tangent is bounded in the two-copy norm. With earlier sources evaluated on actual rows, positive query degrees from their average are bounded by $CE$. This estimate is independent of the number of tags. More explicitly, an exact source monomial at tag $a$ gives an endpoint bounded by the observed proportion of that tag, and these proportions sum to one. For same-block terms the power of $\omega$ increases by one under rooting and the total spatial degree stays unchanged. Their entire norm is at most
\[
 C H_*\,\omega\, M/P\le C H_*\rho .
\]
For $E+H_*\rho$ sufficiently small the analytic estimates apply after summation, including to the denominator inverse. The residual form gives
\[
 E^+\le(1+Ch)E+Ch H_*\rho,\qquad E_0\le 2M_0\eta_0
\]
with $E_0=0$ for finite symbols. Here the constants in the smallness threshold and the recursion are independent of $H_*$. Choose $\eta_0$ first to make the initial contribution small even after multiplication by $e^{CT}$. With $H_*$ now fixed choose $\rho$ to do the same for the forcing term. Iteration closes the induction. The analytic maps converge and evaluate correctly, giving the real identities needed at the next layer. The final scalar maps have the same estimates.
\end{proof}

\begin{lemma}[Finite calculation]\label{lem:error}
Project each local algebra to $p\le K,\ s\le R$, and each pair to these caps \emph{separately in each copy}. Use rounded endpoints in rule 1. The additional error for all specified answers is bounded by
\[
 C(\xi+\omega^{-K}+2^{-R}),
\]
when the parenthesis is sufficiently small. Omit $2^{-R}$ in the finite case.
\end{lemma}
\begin{proof}
Use the unweighted absolute coefficient norm for comparisons. The span of monomials outside the caps is an ideal. Projection commutes with products and analytic functions interpreted in the quotient. For implementation the nonconstant part is nilpotent of index at most $K+R+1$, so Taylor expansion at the constant terminates. In two copies one can use degree $2(K+R)$. Same-block rooting adds one vertex and preserves total spatial degree after merging. Overflow in either copy cannot affect a retained result in this operation.

An earlier source behaves differently. A high-degree source may become a scalar at its endpoint. In an exact pair function of bounded weighted norm the unweighted mass having source degree $p>K$ or $s>R$ is bounded by $C(\omega^{-K}+2^{-R})$. Contraction of this omitted part costs at most that order by tag proportions. Retained monomials require just the stored trees of degree at most $K+1$ with spatial degree at most $R$. Each endpoint error is at most $\xi$, producing a bound $C H_*\xi$ by absolute summation. The weights of earlier pieces have sum at most one. Thus these errors accumulate once per layer evaluation, independently of the number of pieces.

Compare the projected exact fields with those obtained by calculation. The projected reference has small nonconstant norm by Lemma~\ref{lem:radius}. In its small unweighted neighborhood all the operations have bounded Lipschitz constants. For earlier sources this uses the preceding estimate plus the bound $1+H_*\xi$ on the rounded contraction norm. For same-block sources it uses $H_*\delta$. For reciprocals and tangents it uses the uniform neighborhoods from the proof of Lemma~\ref{lem:radius}. If $e$ is the maximum discrepancy over pieces, tags and coordinates, then $e_0=0$ and
\[
 e^+\le(1+Ch)e+Ch(\xi+\omega^{-K}+2^{-R}).
\]
For sufficiently small forcing, iteration keeps every field inside the required neighborhood. One further contraction bounds the historical objective and its derivative. Each continuation row was scalar throughout, so its error is already bounded. Truncated computations of tangents also agree with differentiating the finite decoder since the record is parameter independent.
\end{proof}

\subsection{Size and running time}

Plane forests with $p$ vertices, obtained by adding an artificial root, number at most $4^{p}$ by the balanced parenthesis encoding of ordered trees. They overcount our unordered forests. Vertices have $H_*$ tag choices each. Distributing at most $R$ spatial degrees over the vertices and one query monomial gives an upper bound on the number of needed objects per block of
\begin{equation}\label{eq:count}
 C^{K+1}\binom{R+d(K+2)}{d(K+2)}.
\end{equation}
Use $d=0$ here for the finite case. Tree enumeration, sorting children, products of series, lifting to two copies, contractions, finite Taylor polynomials and layer updates all take polynomially many operations in this bound and the indicated problem sizes. The encoder needs only current counters and the growing message.

Take $\xi$ a sufficiently small multiple of $\eps$, with dyadic rounding. Each endpoint costs $O(L)$ bits. For finite symbols take $K=\lceil\sqrt L\rceil$ and $\delta=\rho\exp(-3\sqrt L)$. For real inputs take
\[
 K=\left\lceil\sqrt{L/\log L}\right\rceil,\qquad
 \delta=\rho\exp(-3\sqrt{L\log L}),\qquad R=\lceil 3L/\log 2\rceil.
\]
Round $\delta$ down to the next dyadic power if needed. In either case $\omega^{-K}\le\eps^3$. In the second case the logarithm of \eqref{eq:count} is $O(K+K\log(1+R/K))=O(\sqrt{L\log L})$. The piece count and counter sizes give the asserted long-history upper bounds. For a short history one can instead send the original symbols with labels or rounded real observations with labels, using $O(n)$ or $O(nL)$ bits, and run the model directly. The choice is public and depends only on the bounds. Together with Lemma~\ref{lem:stable} this proves the upper part of Theorem~\ref{thm:main}.

\subsection{A separation at fixed depth}\label{sec:height}
\begin{corollary}\label{cor:depth}
On a finite alphabet let $H$ be the fixed number of input-label tags. For one layer it suffices to store $O(L^{H+2})$ bits. For two layers it suffices to store $\exp(O(L^{H/(2H+1)}))$ bits. At every fixed maximum depth the cost is $\exp(o(\sqrt L))$, uniformly in the horizon. Thus every fixed depth is strictly cheaper in order than unrestricted bounded-time depth on long histories for $m\ge2$.
\end{corollary}
\begin{proof}
Give the empty forest height zero and a single vertex height one. Only same-block rooting increases height. At layer $j$, local fields use forests of height at most $j$. Products take the maximum of heights and completed sources become scalars. The last contraction requires single trees of height at most $J+1$. These trees contain all subtrees needed by the encoder. The previous norm and projection estimates are unchanged.

At height two the root carries a multiset of singleton children, so at most $H\binom{K+H}{H}$ records suffice per block. Choose constant $\delta<\rho/2$ and $K=\lceil 3L/\log 2\rceil$. There are $O(L)$ pieces and $O(L)$ bits per endpoint. At height three the available children of size $s$ number $a_s=H\binom{s+H-2}{H-1}=O(s^{H-1})$. Their multisets of total size at most $K$ number at most
\[
 e^{tK}\prod_{s\ge1}(1-e^{-ts})^{-a_s},\qquad t>0.
\]
The logarithm of the product is $\sum_{j,s\ge1}a_s e^{-tjs}/j=O(t^{-H})$, since $\sum_{s\ge1}s^{H-1}e^{-us}\le C_Hu^{-H}$ for $u>0$ by integral comparison for $u\le1$ and exponential decay otherwise. Taking $t=K^{-1/(H+1)}$ bounds the logarithmic cost per block by $O(K^{H/(H+1)}+\log L)$. Take $K=\lceil L^{(H+1)/(2H+1)}\rceil$ and $\delta=\rho e^{-3L/K}$.

If the number of children of size $s$ is $e^{o(s)}$ or smaller, the product above converges for each fixed $t>0$. Sending $t$ to zero after taking a limit superior proves subexponential growth at the next height. By induction this holds for every fixed height. For any fixed $D>1$ take $K=\lceil D\sqrt L\rceil$ and $\delta=\rho e^{-3L/K}$. The limit superior of the logarithmic bit cost divided by $\sqrt L$ is at most $3/D$. Now let $D$ grow. This proves the separation without claiming matching rates for individual depths.
\end{proof}

\smallhead{A shorter initial deletion at fixed depth.}
Iterating the discrepancy recursion in Lemma~\ref{lem:stable} bounds the deletion term at row $i>a\ge1$ by $C_J(a/i)(1+\log(i/a))^J$. Indeed prefix averaging adds at most one logarithm by the harmonic sum. One more averaging gives a mean bound with power $J+1$. Hence one may take $a=\lfloor c_J n\eps/(1+L)^{J+1}\rfloor$. The square-root weight used in the main construction avoids dependence of this power on depth.

\smallhead{Why the spatial mesh is fixed.}
A finer mesh can increase the spatial convergence radius, but a mesh of scale $\eta_0$ also costs order $\eta_0^{-d}$ cell tags. The tree enumeration pays for these tags at every vertex and the bound on same-block rooting uses $H_*\rho$. A growing tag set requires retuning $\rho$. The arbitrary-message lower bound below applies even to adaptive meshes.

\subsection{Multiple heads and analytic updates}
\begin{corollary}
The upper bounds, including Corollary~\ref{cor:depth}, extend to parallel causal heads combined by row-bounded linear maps, with each score matrix bounded as in Section~2. They allow an analytic feed-forward residual increment of uniformly bounded internal depth, provided real states stay uniformly bounded and its coordinate maps are analytic on a common neighborhood with uniform bounds there.
\end{corollary}
\begin{proof}
Take maxima over heads and coordinates. Each numerator and denominator uses the same source rules and meets the preceding bounds. Combining outputs with bounded absolute row sums preserves the estimates, including tangents. For scores $(Qz)^\top(Kz')/d_h$ in head dimension $d_h$, the sum of absolute entries of $Q^\top K/d_h$ is at most the product of the maximum absolute row sums. Its directional bound follows by the product rule. Ordinary $1/\sqrt{d_h}$ scaling alone gives no such uniform assertion.

Within a residual increment a fixed number of row-bounded affine maps and analytic coordinate functions has uniform local series and Lipschitz bounds by the same Taylor estimates. Only the outer residual adds $h$ times this increment, so the layer recursion still has multiplier $1+Ch$. Exact Gaussian error linear units and SiLU satisfy these conditions with bounded row sums and biases. Their at-most-linear growth on the real line gives the required state bound by iterating $1+\|z^+\|_\infty\le(1+Ch)(1+\|z\|_\infty)$. Pointwise compositions preserve tree height. This argument assumes no unscaled normalization map between residual steps.
\end{proof}

\section{Independent choices hidden in order}\label{sec:pack}

We prove the lower bounds in Theorem~\ref{thm:main} using the original horizon alone. A short pattern will distinguish each pair of histories. Which pattern works may depend on both histories. Two issues are important. We need many independent choices at the same pattern length, and an integer discrepancy of one must survive normalization by a possibly enormous horizon. We arrange the choices first and then enlarge their discrepancies by repeating symbols. All separations will be in the observed scalar units, with no access to internal attention weights or symbolic coefficients.

\smallhead{Two counts of a pattern.}
For a word $W$ and a pattern $w$ of length $k$, the strict count is the number of tuples $i_1<\cdots<i_k$ whose letters spell $w$ in $W$. The weak count allows $i_1\le\cdots\le i_k$. The inclusive attention mask will produce the weak count, since it allows the same row to contribute again in the next layer. To pass between the two, partition each weak tuple into runs of equal indices. The letters of $w$ must be constant within each run. For each such partition the number of tuples is the strict count of the contracted pattern. In particular, whenever two words agree in all strict counts of lengths below $k$, their weak and strict count differences coincide at length $k$.

\begin{lemma}[Independent differences at one length]\label{lem:orderedchoices}
Fix integers $k\ge2$ and $r\ge2$. Use letters $X,Y$ and a disjoint alphabet $\mathcal A$ of $r$ letters. There are $2^{r^{k-2}}$ words of length
\[
 G=(3\cdot 2^{k-2}-1)r^{k-2}
\]
agreeing in all strict counts of lengths less than $k$. For any two distinct words some pattern in $XY\mathcal A^{k-2}$ has different strict counts. If each letter of both words is repeated $D$ times, for a positive integer $D$, the shorter counts still agree and the weak counts of this pattern differ by at least $D^k$ in absolute value.
\end{lemma}

\begin{proof}
Represent a word by the polynomial
\[
 F(W)=\prod_{i=1}^{|W|}(1+z_{W_i})
\]
in noncommuting letters $z_b$, multiplying in order. The coefficient of a monomial is its strict count. For each address $s$ over $\mathcal A$ form a pair of words. Start with $U_\varnothing=XY$, $V_\varnothing=YX$. To extend an address by $c\in\mathcal A$ take
\[
 U_{sc}=U_s c V_s,\qquad V_{sc}=V_s c U_s .
\]
The two words at address $s$ have the same multiplicities of individual letters and length $3\cdot2^{|s|}-1$, by the recursion that doubles the preceding length and adds one.

Write $\Delta_s=F(U_s)-F(V_s)$ and $B=F(V_s)$. Then
\[
 \Delta_{sc}=\Delta_s(1+z_c)B-B(1+z_c)\Delta_s .
\]
At the empty address the difference is $z_Xz_Y-z_Yz_X$. Inductively, every monomial in $\Delta_s$ contains both $X$ and $Y$, and all terms below degree $j=|s|+2$ vanish. Indeed the two occurrences of $\Delta_s$ with a constant multiplier cancel. If $E_s$ denotes its degree $j$ part and $B_1$ the degree one part of $B$, then
\[
 E_{sc}=E_s(B_1+z_c)-(B_1+z_c)E_s .
\]
Project $E_s$ onto the monomials starting with $XY$ and continuing only in $\mathcal A$. Denote the coefficient row by $v_s$, indexed by the possible tails. The second product above contributes nothing to this projection at the new degree, since deleting the first letter of a projected word leaves no $X$. Thus
\[
 v_{sc}=v_s\otimes (b_s+e_c),\qquad v_\varnothing=1 ,
\]
where $b_s$ counts the letters of $\mathcal A$ in $V_s$ and $e_c$ is the corresponding unit vector. For each fixed $s$ the $r$ choices of last factor form a basis. Their matrix is the identity plus a matrix with every row equal to $b_s$, of determinant $1+\sum_c b_s(c)>0$. If the rows $v_s$ at one length form a basis, tensoring each with its own basis therefore gives a basis at the next length. Explicitly, in any putative dependence among the new rows, apply the dual functional of one old basis row to the first tensor factor. It isolates the combination of last factors over that address, whose coefficients must all vanish. This proves independence for all addresses of length $k-2$.

In a fixed order concatenate one word from each such pair, choosing independently. The difference of any two products of the corresponding polynomials telescopes over the differing choices. In degree $k$ only the constant terms of all surrounding factors contribute, so the projected difference is a signed sum of distinct independent rows. At least one integer coordinate has magnitude at least one whenever a choice differs. There are no differences in smaller degrees.

Repeating each symbol $D$ times substitutes $(1+z_b)^D-1$ for $z_b$. This has no constant term and linear term $Dz_b$, so the leading difference is multiplied by $D^k$. The assertion about weak counts follows from the contraction argument.
\end{proof}

\smallhead{Realizing letters within the parameter bounds.}
We will need the indicator of any particular letter, and that of the entire active alphabet $\{X,Y\}\cup\mathcal A$. Add a dummy symbol outside this alphabet. Write $\tau=\min(T,1)/2$. In the finite case use $r=2$, reserving one further symbol for the loss readout. The entrywise lookup can supply all these indicators and a constant one, with common indicator amplitude $a=1$.

In the real case take $r=k$. A growing lookup table is unavailable. Assign the $k+3$ symbols, including the dummy, the first-coordinate inputs
$\xi_i=i/(k+4)$, $1\le i\le k+3$, with all other coordinates zero. A constant one and the first coordinate are available at initialization. With one preparation layer of step $\tau$ and attention coefficient zero, write $\tau\tanh(x-\xi_j)$ into fresh coordinates for every $j$, where $x$ denotes the scalar input. Each row absolute sum and bias magnitude in this preparation is at most one.

We claim that every indicator on these nodes, multiplied by
\begin{equation}\label{eq:tinyindicator}
 a=\exp(-A_* k),
\end{equation}
is a linear form of absolute coefficient sum at most one on the constant and prepared coordinates, for a fixed sufficiently large $A_*$ depending only on $T$. To see this let $u_i=e^{2\xi_i}$ and $P_*(z)=\prod_j(z+u_j)$. Given target values $f_i\in[0,1]$, form
\[
 R(z)=\frac{1}{P_*(z)}
 \sum_i f_i P_*(u_i)\prod_{\ell\ne i}\frac{z-u_\ell}{u_i-u_\ell}
 =\sum_j\frac{\rho_j}{z+u_j}.
\]
This proper rational function interpolates $f_i$ at $u_i$. Its residue $\rho_j$ is the numerator at $-u_j$ divided by $P_*'(-u_j)$. The nodes lie in $[1,e^2]$ and $|u_i-u_\ell|\ge 2|i-\ell|/(k+4)$. Consequently
\[
 \prod_{\ell\ne i}|u_i-u_\ell|
 \ge (2/(k+4))^{k+2}(i-1)!(k+3-i)!
 \ge e^{-Ck}.
\]
For the last inequality use $(i-1)!(k+3-i)!\ge(k+2)!/2^{k+2}$. The same estimate applies at each pole. Bounding numerator factors by $2e^2$ now gives $\sum_j|\rho_j|\le\exp(C k)$. Now
\[
 R(e^{2x})=\sum_j\frac{\rho_j}{2u_j}\big(1-\tanh(x-\xi_j)\big).
\]
Including the factor $\tau^{-1}$ for the prepared coordinates proves the claim. Increase $A_*$ if necessary so $a\le 2^{-16}$. All subsequent layers leave these coordinates unchanged. We use the linear forms directly as rows of the permitted matrices.

\section{Reading a difference through normalized attention}\label{sec:lower}

\smallhead{Length and available scores.}
In the proof below $D$ denotes the integer repetition factor. The value map in~\eqref{eq:attn} will be specified by the scalar row it reads. Take the repeated words of Lemma~\ref{lem:orderedchoices}, prepending $P=n-DG$ dummies. The following choices also specify an interval $I$ of real controls $q$ and a radius $R_0$ used only in the proof.
\begin{center}
\begin{tabular}{@{}lllll@{}}
\toprule
Inputs & Length condition & Repetition $D$ & $I$ & $R_0$\\
\midrule
Finite & $n\ge2048G$ & $\lfloor n/(1024G)\rfloor$ & $[1/2,1]$ & $128$\\
Real & $n\ge4G a^{-2}$ & $\lfloor n a^2/(2G)\rfloor$ & $[e^{-a},1]$ & $a^{-2}/8$\\
\bottomrule
\end{tabular}
\end{center}
Each floor retains at least half its argument. All histories have the same length $n$ and the same dummy prefix. In the real case we can use any one fixed label on every row since we will ask only about scalar readouts. In the finite case set $x_{n+1}$ to the dummy and use exactly $y_i=x_{i+1}$. The reserved sixth symbol is never a target.

Fix a distinguishing pattern $w=w_1\cdots w_k$. Use the constant query coordinate against the scaled active indicator with score coefficient $(\log q)/a$. This gives score zero on dummy sources and $\log q$ on active ones, with total absolute sum of the score matrix at most one for $q\in I$. Indeed the only possibly nonzero row of $Q$ is the linear form for the scaled active indicator multiplied by $(\log q)/a$, in the row corresponding to the constant coordinate. The interval was chosen so that this last scalar has absolute value at most one. Let $\chi_j(i)$ be the indicator of $w_j$ at active position $i$, numbering the active positions from one. Let $v_{1,i}=a\chi_1(i)$ and set
\[
 h=\frac{\tau}{k-1},\qquad t=\frac1{256}.
\]
For $j=2,\ldots,k$, read the preceding scalar as a value and form
\begin{align}
 H_{j,i}&=\frac{q}{P+qi}\sum_{u=1}^i v_{j-1,u},\label{eq:prefixreader}\\
 v_{j,i}&=\frac h3\left(\tanh(a\chi_j(i)+tH_{j,i})
 -\tanh(a\chi_j(i))-\tanh(tH_{j,i})\right).\label{eq:patternreader}
\end{align}
Each step writes the three terms, each multiplied by $h$, into three fresh zero coordinates. Taking their signed combination with row $(1,-1,-1)/3$ gives the scalar used at the next step or at readout. The local indicator and attention rows have absolute sums at most one separately. The total time including preparation is at most $2\tau\le T$. The scalar vanishes off the designated letter, including on every dummy. Thus the prefix formula includes all sources in the denominator and the current token in both sums, as required by the model. The unmodified constant and input features are available at each layer because all updates outside that step's fresh coordinates vanish. The construction has width $O(k)$ and uses no positions.

\smallhead{The first nonzero difference.}
Continue the displayed recurrence in $q$ to the complex disk $|q|\le R_0$. No logarithm is used in this continuation. The length choices imply $R_0DG/(P-R_0DG)\le1/4$. Inductively $|v_{j,i}|\le1$ and $|H_{j,i}|\le1/4$, since $|\tanh z|\le1$ on $|\operatorname{Im}z|\le\pi/4$. For the latter inequality, the squared magnitudes of $\cosh z$ and $\sinh z$ differ by $\cos(2\operatorname{Im}z)$, which is nonnegative there. In particular every scalar is analytic on a neighborhood of the disk.

Write $C_{j,i}$ for the weak count of the first $j$ pattern letters ending exactly at active position $i$. Then $C_{1,i}=\chi_1(i)$ and $C_{j,i}=\chi_j(i)\sum_{u\le i}C_{j-1,u}$. By induction the series of $v_{j,i}$ has no terms below degree $j-1$, and
\[
 [q^{j-1}]v_{j,i}
 =a\left(-\frac{ht\tanh^2(a)}{3P}\right)^{j-1} C_{j,i}.
\]
Indeed the prefix step supplies one power of $q$ with multiplier $1/P$. At a matching letter the difference of the two varying hyperbolic tangents has slope $-t\tanh^2(a)$ in $H$ at zero. Terms of higher order cannot contribute at this degree.

Take the scalar mean of $v_k$, assigning zero on the dummy prefix. For cross entropy on $m$ symbols use $v_k$ as the sole possibly nonzero logit on the reserved symbol. The loss at each row is $\log(m-1+e^{v_k})$, analytic and bounded on this disk because $|v_k|\le1$ and the argument of the logarithm has positive real part. Its slope at zero is $1/m$. Because $k-1\ge1$, terms at least quadratic in $v_k$ have order strictly greater than $k-1$. Consequently the coefficient of interest in the mean loss is exactly $1/m$ times that for the mean scalar. For derivatives alone, take a zero readout and perturb it by the signed row producing $v_k$, in the scalar case or on the reserved logit. The measured derivative is exactly the scalar mean or $1/m$ times that mean. These are admissible unit directions.

For each of these measurements let $F$ denote its difference between the two histories, bounded by a constant $B_0$ throughout the disk. Lemma~\ref{lem:orderedchoices} now gives
\[
 |[q^{k-1}]F|\ \ge
 c\,\frac{aD}{n}
 \left(\frac{ht\tanh^2(a)D}{3P}\right)^{k-1}
 \ \ge
 \begin{cases}
 \exp(-C k^2),&\text{finite},\\
 \exp(-C k^2\log k),&\text{real}.
 \end{cases}
\]
Here $\tanh(a)\ge a/2$, $P\le n$ and $h\ge\tau/k$. In the finite case $\log G=O(k)$ and $D/n\ge1/(2048G)$. In the real case $\log G=O(k\log k)$ and $D/n\ge a^2/(4G)$. Repeating the active symbols therefore keeps the separation bound independent of any additional increase in $n$.

\smallhead{An admissible real query.}
The coefficient is computed at zero, outside the available control interval. Let $p\ge k$ and let $F_p$ be the Taylor polynomial through degree $p$. On $I$ the remainder is at most $B_0 R_0^{-p}/(R_0-1)$ by Cauchy's estimate. For an interval of length $b$ in $[0,1]$, interpolate $F_p$ at $p+1$ equally spaced points. In the $j$th Lagrange basis polynomial, $0\le j\le p$, each numerator coefficient is bounded by $2^p$, and the absolute denominator equals $(b/p)^p j!(p-j)!$. Summing gives the coefficient bound
\[
 |[q^{k-1}]F|\le E^p\left(\sup_{q\in I}|F(q)|+
 \frac{B_0 R_0^{-p}}{R_0-1}\right),\qquad E=4e/b,
\]
using $p!\ge(p/e)^p$. For finite inputs $E=8e<128$, so $p=\lceil C' k^2\rceil$ with sufficiently large $C'$ makes the amplified tail less than half the coefficient lower bound. For real inputs $b\ge a/2$, so $E\le8e/a$ and $E/R_0\le64e a\le\sqrt a$. Now $p=\lceil C' k\log k\rceil$ suffices by~\eqref{eq:tinyindicator}. Dividing by $E^p$ preserves the two exponential orders, with changed constants. Hence some permitted real network separates each pair on the chosen measurement.

\smallhead{From separation to bits.}
Write $b_*$ for the worst-case bit budget. When the real-query separation exceeds $2\eps$, fix a random tape on which at least two thirds of the finite packing succeed, by averaging. All successful histories must have different messages because the event covers every query simultaneously. Counting the available messages gives $b_*\ge r^{k-2}-O(1)$.

For finite inputs take $k$ the integer part of a sufficiently small constant times $\min\{\log(2n),\sqrt L\}$. Whenever this minimum is large, both the length condition and the required separation hold, yielding the claimed lower bound on $\log(1+b_*)$. For bounded minima a constant lower bound follows from two different constant words on $X$ and $Y$. Give the $X$ indicator as scalar output or as the reserved logit, again using a zero readout for the derivative version. The resulting gaps are fixed positive constants since no target is the reserved symbol.

For real inputs put $u=\min\{\log(2n),\sqrt{L\log L}\}$. For large $u$ choose $k=\lfloor c_0 u/\log u\rfloor$. Then $k\log k$ is of order $u$ and at most $c_0u$, so small $c_0$ ensures the length condition. Also $k^2\log k\le c_0^2 u^2/\log u\le C c_0^2 L$ by monotonicity at large $u$, ensuring separation. Since $r=k$, the packing gives $\log(1+b_*)\gtrsim u$. Independently, constant real histories with first coordinates spaced by $3\eps$ are distinguished by their linear mean or its readout derivative. This gives $b_*\gtrsim L$ for every $n$. Combining the two lower bounds by their maximum gives order at least $\log L+u$, including bounded $u$. This proves the real-input lower bound and the finite lower bound for $m\ge6$.

\section{Two symbols suffice}\label{sec:binary}

There is no spare dummy or never-target class on a binary alphabet. We replace the independent directions, the padding and the loss readout separately.

\smallhead{Binary directions.}
Use brackets $[U,V]=UV-VU$ in the noncommuting polynomial algebra. Start the word recursion of Lemma~\ref{lem:orderedchoices} with $01,10$ and allow each extension $c$ to be either bit. The order-$k$ differences still vanish below degree $k$. Their homogeneous parts span the space of all brackets formed from $[z_0,z_1]$ by successively bracketing on the right with $k-2$ individual letters. Indeed for each parent the two vectors $B_1+z_0,B_1+z_1$ span both letters, by the same determinant computation as before.

Take $k=4+3j$. This span has dimension at least $2^j$ even after projection onto words starting in zero. To see this, suppress the $z$ and start with $[0,[0,[0,1]]]$. Successively bracket on the right with either $[0,[0,1]]$ or $[[0,1],1]$, independently $j$ times. These polynomials are in the span by antisymmetry and
\[
 [U,[V,W]]=[[U,V],W]-[[U,W],V].
\]
In increasing lexicographic order their first monomials start with $0001$ and then concatenate the chosen blocks $001$ or $011$. At each multiplication the reverse product starts strictly later. The $2^j$ distinct first monomials survive projection and give independence. Select that many actual address pairs with independent projected differences and concatenate one word from each. As before the resulting family has $2^{2^j}$ choices, length $G=2^j(3\cdot 2^{k-2}-1)$, identical shorter counts and, after repetition by $D$, a weak count discrepancy at least $D^k$ for some pattern starting in zero.

\smallhead{Padding with two runs.}
Keep a constant one and both binary indicators in distinct, unchanged lookup coordinates. Local and head rows have separate norm budgets. Write $s=\min(1,T)/3$. We specify constants in order. For a row let $p$ be the inclusive fraction of ones and $b$ the indicator of a zero. One uniform head and a step of length $s$ yield the linear form
\[
 y=\frac{s}{3}\big(\tanh(b+p)-\tanh b-\tanh p\big).
\]
As in \eqref{eq:patternreader}, three fresh coordinates suffice. It vanishes on every one and on every initial zero. For a zero with $p=1/2$ its value $y_*$ is strictly negative.

We need a flat response near $y_*$ while retaining an exact zero at $0$. Put $\ell=100k$, $u=e^{2y}$, $u_*=e^{2y_*}$ and $u_i=e^{2i/(\ell+1)}$, $1\le i\le\ell$. With $D_0(u)=\prod_i(u+u_i)$ set
\[
 f(y)=1-\frac{D_0(1)}{D_0(u)}
              \left(\frac{u-u_*}{1-u_*}\right)^\ell .
\]
Then $f(0)=0$ and $|f(y)-1|\le(C|y-y_*|)^\ell$ near $y_*$. One more step of length $s$, with no attention contribution, writes $s\tanh(y-i/(\ell+1))$ into fresh coordinates. Partial fractions as above express $f$ as a linear form on these coordinates and the constant. The numerator at each pole is at most $C^\ell$, and
\[
 |D_0'(-u_i)|\ge (2/(\ell+1))^{\ell-1}(i-1)!(\ell-i)!\ge e^{-C\ell}.
\]
The constant at infinity is also at most $C^\ell$ in magnitude. Thus for a fixed sufficiently large $B\ge1$, the forms $A f(y)$ and $A(f(y)+1-b)$ each have absolute coefficient sum at most one, where $A=e^{-Bk}$.

Fix $C_*=100(B+10)$ and assume $n\ge 2G e^{C_* k}$. Set $D=\lfloor n e^{-C_* k}/G\rfloor$ and $P=n-DG$. Prepend $P_0=\lceil P/2\rceil$ zeros and $P_1=P-P_0$ ones to every repeated word. In the active suffix $|p-1/2|\le C e^{-C_* k}$. Therefore $f(y)$ is identically zero throughout the padding and on every one, and on each active zero differs from one by at most $e^{-50 C_* k^2}$ for sufficiently large $k$. This uses the order of choices above. The gate degree was fixed before choosing the suffix fraction.

\smallhead{Removing the common denominator.}
Keep $t=1/256$ as before. Use $Af(y)$ for $v_1$ and the second form times $(\log q)/A$ as source score with constant query, $q\in[e^{-A},1]$. Use the exact binary lookup indicators for all subsequent letters in \eqref{eq:patternreader}, so their amplitude is one, and take $h=s/(k-1)$. Padding values remain zero by causality. First idealize the gate on active zeros to exactly one. Scores then give weight one to initial zeros and weight $q$ to initial ones and all active rows. The analogue of \eqref{eq:prefixreader} on the suffix is
\[
 \frac{q}{P_0+qP_1+qi}\sum_{u\le i}v_{j-1,u}
 =\frac{z}{P+zi}\sum_{u\le i}v_{j-1,u},
 \qquad z=\frac{Pq}{P_0+qP_1}.
\]
Thus the long run of ones does not limit the analytic radius in $z$. Only the ideal recurrence is continued in $z$, without continuing any logarithm. This variable ranges over an interval in $[0,1]$ of length at least $A/4$, since $dz/dq\ge1/2$. The ideal mean difference is analytic and bounded on $|z|\le e^{C_* k/2}$ by the disk argument above. Its order-$(k-1)$ coefficient has magnitude at least
\[
 \frac{AD}{n}\left(\frac{ht\tanh^2(1)D}{3P}\right)^{k-1}
 \ge e^{-2C_* k^2}
\]
for large $k$, using $D/n\ge e^{-C_* k}/(2G)$ and $\log G=O(k)$. Apply the previous interpolation bound at degree $8k$. The factor is at most $(16e/A)^{8k}\le e^{C_* k^2/4}$, and the unamplified remainder is $O(e^{-4C_* k^2})$. The ideal mean gap therefore exceeds $e^{-3C_* k^2}$ at some real control. Returning to the actual gate changes the initial value and each score by at most $e^{-50 C_* k^2}$. Each real normalized average is Lipschitz in the maximum value and score errors on these bounded ranges, uniformly in its length. Even iterating a fixed Lipschitz factor $k$ times costs only $e^{O(k)}$. The gap remains at least $e^{-4C_* k^2}$. The two preparation steps and the remaining updates have total time $3s\le T$.

\smallhead{Removing the reserved class.}
Give the final row a zero response. The two histories have identical target counts since letter multiplicities, first input and final response agree. On one class use logit $(c+v_k)/2$, $c=0,1$, and zero elsewhere. Subtract the two loss queries and then difference the histories. The target-dependent term cancels. The remaining scalar function of $v_k$ has nonzero slope at zero because $t\mapsto e^t/(m-1+e^t)$ is strictly increasing. It is bounded analytic on $|v_k|\le1$. Each row has $v_k$ vanishing through degree $k-2$, so nonlinear powers cannot contribute at degree $k-1$. Hence the same leading coefficient argument applies up to a fixed factor. At least one of the two loss queries has half the resulting gap. For derivatives use the two constant logits $c/2$, perturbing each by $v_k/2$. Their derivative difference is a nonzero multiple of the scalar mean. The scalar mean alone is also its own zero-readout directional test.

Choosing $k=4+3j$ just below a sufficiently small multiple of $\min(\log(2n),\sqrt L)$ now proves \eqref{eq:finite} for every $m\ge2$ by the same packing argument. For bounded minima two constant words suffice, using the same final response and a constant class logit when their target counts differ. At $n=1$ one may use different final responses or distinguish the inputs directly by a single lookup. This proof gives no positive uniform lower bound on the gap at ordinary numerical precision.

\section{Numerical checks and a training comparison}

We separate tests of the optimal-order construction, the distinguishing reader and the practical quadrature rule. They use different networks. None measures scaling of a pretrained language model. The numerical training study appears in the appendix. The code, raw numerical tables, prespecified comparisons, extra analyses and source identifiers accompany the manuscript.

\smallhead{Direct evaluation and a small separating signal.}

The first check instantiates the algebra, including completed-block and same-block contraction. Starting from a scalar symbol plus $0.1$, take three steps of size $1/3$ with scores $0.8 z_i z_u$, values $z_u$ and update nonlinearity $\tanh(0.5z_i+0.9H_i-0.1)$. Precede two eight-symbol blocks of $\pm1$ by $P$ zeros. Append one $+1$ after the historical mean. Use clustered, alternating, paired and seeded random orders. Compare the terminal mean, the new-row output and both derivatives with respect to the initial bias to full causal evaluation. Derivatives use complex step $10^{-20}$ with an independent centered-difference check of the dense answers to within $2\cdot10^{-8}$.

\begin{table}[ht]
\centering
\caption{Maximum absolute error over the four orders of the input symbols and four scalar tests. The columns vary the retained forest degree $K$. Endpoints are computed from integer counts.}\label{tab:forest}
\begin{tabular}{@{}lrrrr@{}}
\toprule
$P$ & $K=0$ & $K=1$ & $K=2$ & $K=3$\\
\midrule
32 & 0.1732 & 0.01173 & 0.1899 & 0.2051\\
64 & 0.05815 & 0.006414 & 0.02066 & 0.01019\\
128 & 0.01637 & 0.001790 & 0.001789 & 0.0003924\\
256 & 0.004495 & 0.0003282 & 0.0001323 & 0.00001314\\
\midrule
Trees per block & 2 & 6 & 20 & 72\\
\bottomrule
\end{tabular}
\end{table}

At $P=32$ raising the order from one to three makes the approximation much worse. Convergence needs sufficiently short \emph{relative} intervals. At $P=256$ the same change reduces the error by a factor of about 25. Repeating the 64 configurations with endpoint grid $2^{-8}$ gives, for example, $1.307\cdot10^{-5}$ in the bottom right. Counting trees makes the price clear. For these small inputs sending the symbols directly is cheaper.

A separate integer test constructs every address pair for $r=2$ and $k=2,\ldots,6$. It checks the vanished short differences, the projected product formula, nonsingularity by reduction modulo $1000003$, equal weak and strict differences for selected concatenations and the predicted factor $3^k$ after replication. For a direct evaluation at $k=4$ flip only the first address, read $XY00$, set $P=512G$, $D=1$, $q=3/4$, $t=1/256$, and use the full unit duration $h=1/3$ per step in this finite example. At 160 decimal digits the mean difference is $-5.223\cdot10^{-29}$ and the six-class loss difference is $-8.705\cdot10^{-30}$. A smaller $t=10^{-24}$ checks the leading coefficient separately. The latter test needed increased working precision to resolve cancellation. The real-interval argument proves existence, with no promise that the gap is easy to detect.

\smallhead{One real coordinate.}
An additional check uses the actual interpolated indicators of Section~\ref{sec:pack}. Set $r=k$ and take every address, flipping only the first. Use the $k+3$ equally spaced real inputs in the proof. Compute the gate rows by residues and independently solve the Cauchy system. Select the largest inverse power of two $a\le1/4$ for which the absolute row sums, including the coefficient of the constant and charging the preparation time $1/2$, are at most $1/2$. This finite-instance scaling tests the construction without calibrating the asymptotic constant $A_*$. Use $D=1$, $n=4Ga^{-2}$, $q=\exp(-a/2)$, $h=1/(2(k-1))$ and $t=1/256$. The constant initial run is handled by its multiplicity, using the exact zero indicator on the dummy. Directly sum the normalized attention recursion on all active rows, with scores calculated from the interpolated active indicator. Compare its mean gap to the degree $k-1$ term.

\begin{center}\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$k$ & Active length & $-\log_2 a$ & Max. row sum & Bits to write $n$ & Mean gap\\
\midrule
2 & 2 & 21 & 0.3345 & 46 & $-5.70190\cdot10^{-50}$\\
3 & 15 & 26 & 0.2674 & 58 & $3.94571\cdot10^{-99}$\\
4 & 176 & 30 & 0.4424 & 70 & $-2.86223\cdot10^{-158}$\\
\bottomrule
\end{tabular}
\end{center}

The previous choice $n=4Ga^{-10}$ required 310 horizon bits at $k=4$. The smaller horizon here comes from changing the analytic radius, with the same numerically fitted gate scales. At both 520 and 680 decimal digits, relative disagreement with the leading term was below $10^{-10}$, and the two runs agreed to within $10^{-15}$ in relative error. Such lengths and gaps make the application of an asymptotic packing to ordinary deployments particularly delicate. This is a check of a mechanism, with no claim that the exhibited finite instances are efficient ways to convey a bit.

\section{Related work and boundaries}\label{sec:related}

\smallhead{Path compression.}
The closest rate comparison is Theorem 1.5 of Ferrucci, Perr\'ee and Lyons \cite{flp}. They optimize the degree and partition size in local representations for bounded linear controlled differential equations. At fixed radius their optimal truncation degree already grows as the square root of log inverse accuracy, with a corresponding stretched-exponential interval count. We assign no novelty to this balance. Their objective prices the entries in a specified path representation. Our upper bound must handle the singular first prefix, changing real normalizers and parameter tangents, while our converse ranges over arbitrary bit strings. In particular it must exhibit enough distinct measurable effects after the prefix normalizations. The extra logarithm in the real-input packing comes from $\log G=\Theta(k\log k)$ with $r=k$. The gate cost alone contributes only $O(k)$ to $\log(1/a)$.

Neural rough differential equations, log controlled models and signature patches already exploit local ordered summaries \cite{morrill,walker,rough}. Neural Chen--Fliess expansions give a useful comparison for analytic dependence on controls \cite{hanson}. Forests and their interlacings have established roles in series expansions \cite{bruned,manchon}. On the directed graph with edges to each predecessor, the finite counts in \eqref{eq:root} are normalized counts of label-preserving tree homomorphisms. The relation of tree counts to message passing is also established \cite{boker}. The role of the two bidegree caps here is to make a quantitative decoder whose cost includes rounding a completed block without paying repeatedly for every earlier block.

\smallhead{Order, precision and attention.}
Learning positional information without explicit positions is empirically established \cite{haviv}. Compositional analysis of masked networks addresses state and computation with its own precision assumptions \cite{nowak}. Streaming attention and uniform attention coresets \cite{chen,liberty} address inputs where the key and value geometry is already specified. In our setting, even the input embedding and every hidden layer may be chosen after erasure. The discrete literature on $k$-decks \cite{decks} already studies how many collections of scattered counts are possible. A complete count vector has more access than our readers. The selective analytic gate is what transfers an integer count discrepancy into a lower bound with controlled amplitude.

The companion study of causal replay \cite{causal} allows retrospective prefix queries and positional perturbations. An index can then be singled out through a positional direction. Here every lower-bound test must use the symbols and the causal mask alone. The unmasked model in \cite{depth} allows total residual time to increase. Here this budget stays fixed as the precision increases.

\smallhead{Compression before training.}
Dataset sketching \cite{sketch}, text distillation \cite{dilm} and merging tokens with multiplicities \cite{tome} already address parts of the motivation. A representation intended to fit many later models requires an explicit choice of measurements and of error norm. At the elementary level, if the mask in \eqref{eq:attn} is removed, the full histogram of input and response pairs on a fixed alphabet computes the historical mean and loss exactly. In fact a rounded probability vector of $O(\log(1/\eps))$ bits suffices for these means uniformly in $n$. Round its fixed number of entries on an $O(\eps)$ mesh, maintaining nonnegativity and unit mass. A layer can then charge the total variation change in its bounded averages as additive $O(h\eps)$ and iterate the stability estimate. This elementary comparison isolates the cost of the causal mask in the finite setting. Adding positions or demanding every past cut would change the information problem again.

\section{What remains open}

The proof permits the number of layers to grow as the tolerance falls, provided total residual time is bounded. The lower bound uses that freedom. A separate analysis by K. Tyagi, \emph{What a second causal layer can read} (2027), sharpens the general counting upper bounds of Corollary~\ref{cor:depth} for a fixed alphabet of $m$ symbols with shifted labels. At $n\ge\eps^{-\eta}$ for fixed $\eta>0$ it gives $\Theta(L^m)$ bits at one layer and $\exp(\Theta(L^{(m-1)/(2m-1)}))$ bits at two. At three layers it gives $\exp(\Theta(\sqrt L/(\log L)^{1/(2(m-1))}))$ bits. Both converses use a repeated uniform update. These companion statements are separate from the tree proof here. The accompanying fixed-depth supplement (Sections 6--9) extends the storage result to every fixed $J\ge3$. At a long horizon the order of the log bit cost is
\[
 \sqrt L\,\big(\log^{\circ(J-2)}L\big)^{-1/(2(m-1))},
\]
where $\log^{\circ k}$ denotes $k$ successive logarithms. The lower example uses the same update at each step with a clock shared across tokens. Its constants can depend on $J$. It leaves open one parameter choice for all depths, numerical stability at practical scales and general layer normalization. Likewise the terminal guarantee assumes a known horizon. Answering an arbitrary cut in a previously compressed block could require retaining additional information.

Uniform approximation of an empirical risk does imply that a minimizer found to tolerance $\eta$ on the record has full empirical risk at most $2\eps+\eta$ above the infimum in the same class. This follows by comparing both objective values at the candidate and at an arbitrarily near minimizer. It gives no population guarantee or bound on how long a training algorithm follows a particular trajectory. A practical next test should demand a task on which the full contextual predictor beats a count model, paired evaluation after the choice of architecture, and a lossless archive control at each budget. The data in Section~\ref{sec:text} fail the first of these tests.

\appendix
\section{One bit of order per entry}\label{sec:positive}

A table of transition counts says how often an input has each response.
It does not say which histories preceded those responses. We give a
positive quadrature rule that retains a little of this information.
The same archive supports different choices of weights, width and depth.
The bit in the title is additional to the counts and is charged once
per occupied transition and source letter in each bin.

\smallhead{Precedents.}
The cancellation obtained by replacing points by their conditional mean
is familiar from \href{https://arxiv.org/abs/1903.10330}{stationary
quantization and weak error estimates}. Weighted artificial records
also occur in the \href{https://doi.org/10.1214/21-EJS1965}{representative
approach to generalized linear models}. The statistic below is a
second iterated sum of letter and transition indicators, including the
diagonal. The use of ordered sums to summarize paths predates this
application, as illustrated by
\href{https://arxiv.org/abs/2405.20799}{signature patches for attention}.
Our rounding argument uses the classical
\href{https://personal.math.ubc.ca/~oyilmaz/preprints/ffsd_LPY.pdf}{first-order
sigma--delta recurrence and variation estimate} of Section~5 of the
linked paper. Related precedents include
\href{https://cg.iit.bme.hu/~szirmay/errordiffusion7.pdf}{error
diffusion for numerical integration} and a
\href{https://www.tdcommons.org/dpubs_series/10659/}{technical disclosure
on feedback across attention-score tiles}. Here the encoder has no model
or attention scores. The issue is whether local cancellations survive
the changing occupancies, normalizers and source representations at
every subsequent layer.

\subsection{The archive and its positive decoder}

Take a power of two $R_*\ge1$. Partition indices starting at one into
epochs $[N,2N)$ with dyadic $N$, using consecutive bins of nominal
length $L=\max(1,N/R_*)$, reusing $L$ locally in this section. Clip the final bin at $n$. Let $P_j$ count
the inputs before bin $j$. For each of its rows let $u_{i,c}$ count
occurrences of source letter $c$ from the start of the bin through row
$i$, inclusively. Write $g=(x,y)$ for an input and its response,
$g_i=(x_i,y_i)$, $n_g$ for its bin multiplicity and
$m_c=\sum_y n_{(c,y)}$. In the next-symbol application $y_i=x_{i+1}$.
Accumulate, within the bin,
\[
 S_{gc}=\sum_{i:g_i=g}u_{i,c},\qquad
 \mu_{gc}=S_{gc}/n_g\quad(n_g>0).
\]
These are means of raw counts. Normalizing each prefix first would give
a different representative. All sums are integers computable in one
pass, delaying a transition until its response is available.

The archive stores the exact $n_g$ and encodes an approximation
$\nu_{gc}$ to each mean. For a singleton take the exact counts.
For a larger bin let $a=\mathbf{1}_{\{c=x\}}$, so $a\le\mu_{gc}\le m_c$.
Maintain one integer $E$ per $(g,c)$, initialized to zero at each epoch.
Choose $q=2^b-1$, with $b=1$ sufficient. In chronological bin order set
\[
 X=E+q(S_{gc}-n_ga),\qquad w=n_g(m_c-a).
\]
Let $k$ be the nearest integer to $X/w$ clipped to $[0,q]$, rounding
ties upward. Use $k=0$ if $w=0$ and skip empty groups. Emit only $k$
besides the counts and set
\[
 E\gets X-wk,\qquad \nu_{gc}=a+(m_c-a)k/q.
\]
Absent letters need no code. Only the encoder needs the carry. At each
boundary in the epoch, restoring the bin index,
\begin{equation}\label{eq:zpositivecarry}
 E=q\sum_{j\text{ so far}} n_{j,g}(\mu_{j,g,c}-\nu_{j,g,c}),
 \qquad |E|\le L^2/2 .
\end{equation}
A term with $n_{j,g}=0$ contributes zero without forming the mean. Indeed $X-E$ before the update lies in $[0,qw]$. If $X$ lies outside
this interval clipping can only reduce the old magnitude. Inside it
the new magnitude is at most $w/2$. This argument allows arbitrary
changes in $n_g$ and $m_c$, including zeros.

With $s$ possible labels one bin costs at most
$ms\lceil\log_2(L+1)\rceil+m^2sb$ bits for public layout and horizon.
The running sums and carries need $O(m^2s\log(2+qL^2))$ working bits.
No archive of exact within-bin positions is needed.

\smallhead{Evaluation.}
Use one state per occupied group in each bin, initialized from its
input letter. For query group $g$, give every earlier bin's groups
their full multiplicities. In the current bin assign group $(c,y')$
weight $\nu_{gc} n_{(c,y')}/m_c$ when $m_c>0$. Apply the usual
softmax using these nonnegative weights in both sums. At the readout
give each group weight $n_g$. The response indexes the quadrature
stratum for a labeled empirical objective. The network itself never
receives a response as a feature. Newly appended inputs are processed
as singletons, without requiring their labels for prediction.

\begin{theorem}[Feedback rounding]\label{thm:feedback}
Under the bounded causal residual model, the archive with $b\ge1$
gives absolute error at most $C/R_*^2$ for mean scalar readouts,
mean cross entropy, individual outputs on any appended suffix and
their first directional derivatives. The bound holds simultaneously
over the networks, directions and suffixes in the model. The constant
depends only on $m,s,M_0,T$. Means may end at any completed bin or
after any number of appended inputs.

Alternatively, omit feedback and use any model-independent nonnegative representatives
with $|\nu_{gc}-\mu_{gc}|\le \tau$ times the actual bin length,
$0\le\tau\le1$, keeping singletons exact and absent letters at zero.
The bound becomes $C(R_*^{-2}+\tau/R_*)$.
\end{theorem}

\begin{proof}
Write $\eta=R_*^{-2}$ for feedback and
$\eta=R_*^{-2}+\tau/R_*$ otherwise. Include a directional tangent in
each state. For a layer let $K_\ell(p,z)$ collect
\[
 \left(e^{p^\top Qz}Dz,\ e^{p^\top Qz}\right)
\]
and its directional derivative, using the primal parts of $p,z$ in
the display. The residual increment before multiplication by the step
$h_\ell$ is a smooth function of the query and the normalized average
of $K_\ell$. Division of its primal sums gives $H_i$ and the quotient
rule gives its tangent. Lemma~\ref{lem:stable} supplies uniform bounds
on states and derivatives. The same bounds apply to convex mixtures
because the denominator is bounded below and the tangent recursion
uses only weighted averages. In particular the augmented maps have
bounded derivatives through order two in the state variables. This
uses up to three derivatives of the smooth primal operations. Use
maximum norms on states and the $\ell^1$ norm on masses.

\smallhead{A comparison calculation.}
In a nonsingleton bin $P_j\ge N/2$ and $L/P_j\le2/R_*$. Introduce
$Z_{\ell,j}(x,v)$ for nonnegative $\|v\|_1\le 2(1+m)/R_*$, initialized
by the actual lookup and bias. At layer $\ell$ use the residual rule
with query $p=Z_{\ell,j}(x,v)$ and kernel average
\[
 \frac{A_{\ell,j}(p)+\sum_c v_c K_\ell(p,Z_{\ell,j}(c,0))}
      {1+\sum_c v_c},\qquad
 A_{\ell,j}(p)=\frac1{P_j}\sum_{i\le P_j}K_\ell(p,z_{\ell,i}).
\]
The earlier states in $A$ are true states. This calculation is used
only in the proof. Both $u_i/P_j$ and $\nu_g/P_j$ lie in the domain.
For singletons use the true state directly.

The comparison functions have uniformly bounded first and second
derivatives in $v$. Indeed their respective maximum norms $a_\ell$
and $b_\ell$ satisfy
\[
 \begin{aligned}
 a_{\ell+1}&\le a_\ell+C h_\ell(1+a_\ell),\\
 b_{\ell+1}&\le b_\ell+C h_\ell(1+a_\ell^2+b_\ell).
 \end{aligned}
\]
The source states evaluated at zero are constant in $v$. These
inequalities follow by the chain rule and sum to uniform bounds since
$\sum h_\ell\le T$. Between adjacent nonsingleton bins in an epoch,
$A_{\ell,j}$ changes by $O(L/N)$ in $C^1$ in the query. At most $L$
terms join a mean of size at least $N/2$, and causality leaves all old
terms unchanged. The maximum adjacent $C^1$ difference $\Delta_\ell$
of the comparison functions therefore satisfies
\[
 \Delta_{\ell+1}\le(1+C h_\ell)\Delta_\ell+C h_\ell L/N.
\]
This includes changes in every source at $v=0$. Since the initialization
is independent of the bin, $\Delta_\ell=O(L/N)$.

\smallhead{Earlier sources.}
Let $\beta_\ell$ be the largest error of a true or decoded state
against its own comparison, respectively at $u_i/P_j$ or $\nu_g/P_j$,
including singleton errors. For any common family of vector tests
$\Phi_g$ with bounded $C^2$ norm, the true and decoded sums up to any
completed boundary $p_0$ differ by at most $C p_0(\beta_\ell+\eta)$.
To see this, substituting the comparisons costs $C p_0\beta_\ell$.
Expand $\Phi_g(Z_{\ell,j}(x,v))$ at zero. Multiplicities cancel the
constant terms. Both quadratic remainders sum to $O(p_0/R_*^2)$.
For one coordinate in one possibly partial epoch the linear term is
\[
 \sum_j n_{j,g}(\mu_{j,g,c}-\nu_{j,g,c})D_j,\qquad
 D_j=\frac{\partial_{v_c}\Phi_g(Z_{\ell,j}(x,v))|_{v=0}}{P_j}.
\]
Singletons have no such term. The regularity estimates give
$\|D_j\|\le C/N$ and $\|D_{j+1}-D_j\|\le CL/N^2$. With at most
$N/L$ bins, summation by parts and \eqref{eq:zpositivecarry} bound the
term by
\[
 \frac{L^2}{2q}\left(\|D_{\rm last}\|
       +\sum_j\|D_{j+1}-D_j\|\right)
 \le \frac{CN}{q R_*^2},
\]
where the sum runs over adjacent bins. The last carry need not vanish.
For independent rounding the triangle inequality gives $CN\tau/R_*$
instead. Sum over the fixed coordinates and use
$\sum_{N\le p_0}N\le2p_0$ over dyadic epochs.

\smallhead{Closing the recursion.}
Fix the query and apply the earlier-source estimate with test
$K_\ell$ in its second argument. Moving the query costs a further
$C\beta_\ell$. For the true calculation earlier sources already agree
with those used in $A$. In either calculation each current-bin source
of letter $c$ differs from $Z_{\ell,j}(c,0)$ by at most
$\beta_\ell+C/R_*$. Its bin has total relative mass $O(1/R_*)$.
Each comparison uses precisely its own local letter masses and
normalization, so the error in the residual increment is at most
$C(\beta_\ell+\eta)$. For a singleton its own state costs at most
$\beta_\ell$ before the Lipschitz factor, with no earlier contribution
at the first input. Thus
\[
 \beta_{\ell+1}\le(1+C h_\ell)\beta_\ell+C h_\ell\eta,\qquad
 \beta_0=0 .
\]
Iteration gives $\beta_\ell\le C_T\eta$. The earlier-source estimate
now applies to the readout. Every suffix row uses a singleton comparison
and therefore also has the stated individual error. Nothing here
recovers individual outputs inside an old nonsingleton bin.
\end{proof}

\subsection{Two words that separate the summaries}

The need for joint conditioning can be isolated without fitting a
network. In this example write $r=R_*$. Start with $8r-1$ zeros,
append $r$ copies of one of the words
\[
 \mathrm{A}=00110110,\qquad \mathrm{B}=01001110,
\]
and supply a final zero as response only. There are $16r-1$ training
rows. Each word is one bin in the last epoch and each transition
occurs twice per word. The sums $S_g$, in source order $(0,1)$, are
\[
\begin{array}{c|cccc}
 g &00&01&10&11\\ \hline
 \mathrm{A}&(5,4)&(5,2)&(5,6)&(5,4)\\
 \mathrm{B}&(6,5)&(4,1)&(4,5)&(6,5)
\end{array}
\]
Adding over either index gives identical tables. Even an archive
containing all bin transition counts and both sets of raw prefix
means, conditioned separately on the input and on the response, gives
the same message on these two sequences.

Use uniform attention to compute the inclusive fraction $p$ of ones.
Set $a_x(p)=\tanh(x+p)$ and use logits $(0,w a_x(p))$. This is a
one-layer example with $T\ge1$. Keep $x$ in a lookup channel, take
$Q=0$, copy that channel into the value, and write the tanh to a fresh
zero channel with unit step. All parameter bounds hold for $M_0\ge1$
and $|w|\le1$. Consider separately loss at $w=1$ and its derivative at
$w=0$, in nats:
\[
 F_{xy}(p)=\log(1+\exp a_x(p))-y a_x(p),\qquad
 G_{xy}(p)=(1/2-y)a_x(p).
\]

\begin{proposition}\label{prop:zpositivepair}
For either test let $J$ denote the full empirical mean. Then
\[
 J_{\mathrm B}-J_{\mathrm A}\ge\frac{7}{8192r}-\frac4{r^2}.
\]
On these two inputs the worst absolute error of exact pair means
is $\Theta(r^{-2})$. The plain midpoint and independent rounding of
each pair mean to the nearest multiple of the bin length divided by
$255$ both have worst error $\Theta(r^{-1})$.
\end{proposition}

\begin{proof}
Number the last epoch's bins from $j=0$ to $r-1$. Put
$P=8r-1+8j$ and $p=4j/P\in[0,1/4]$. For a local count vector $u$
write $t=u_0+u_1$, $d=u_1-pt$. The actual fraction is $p+d/(P+t)$.
For either test $f$, the bounds $|f'|\le1$ and $|f''|\le3$ give
\[
 f_{xy}\!\left(p+\frac{d}{P+t}\right)
 =f_{xy}(p)+f'_{xy}(p)d/P+\mathcal E,\qquad
 |\mathcal E|\le(5/2)(8/P)^2 .
\]
Since $f'_{x0}-f'_{x1}=a'_x$, the linear part of the difference
between the two objectives is
\[
 \frac{1}{16r-1}\sum_{j=0}^{r-1}
 \frac{(1-2p)(a'_0(p)-a'_1(p))}{P}.
\]
Here $a'_0\ge15/16$, $a'_1\le1/2$ and $7r\le P<16r$. The last
epoch contributes at most $8/15$ of the rows, so the two remainders
together cost at most $4/r^2$. This proves the displayed gap.

Every common answer incurs at least half this gap on one word. The
midpoint $\nu_{gc}=(m_c+\mathbf{1}_{\{c=x\}})/2$ is such an answer.
Its upper bound follows from the $O(8/P)$ change of fraction and
exactness on the initial zeros. For independent byte rounding,
$\nu_{gc}=(8/255)\operatorname{round}(255\mu_{gc}/8)$ in the last
epoch equals $(256/255)\mu_{gc}$ on every entry of the table. Thus
the linear term in the difference of the two rounded answers is
$256/255$ times the true linear term. Subtracting the true difference
leaves a positive term of order $1/(255r)$ plus $O(r^{-2})$. This
lower bound concerns that particular grid.

For exact pair means the composite test as a function of $u$ has
Hessian norm at most $5/P^2$ in $\ell^1$, by differentiating the
fraction twice. Each member is within $7/2$ of its pair mean in that
norm. Centering the expansion at the mean bounds absolute error by
$(8/15)(5/2)(7/2)^2/(7r)^2=1/(3r^2)$.

To verify sharpness take word A. For each pair use $t,d$ as above
for the half-difference of its later and earlier count vectors.
Expansion of the fraction through second order shows that the pair's
true average minus the test at its mean equals
\[
 P^{-2}U_{xy}+O(P^{-3}),\qquad
 U_{xy}=\tfrac12 f''_{xy}(p)d^2-f'_{xy}(p)dt .
\]
Indeed the quadratic terms evaluated at two opposite offsets from
the mean leave precisely the quadratic form of the offset. The
remainder is uniform by bounded third derivatives. For $00$ we have
$(d,t)=(2-3.5p,3.5)$, and for the other pairs $(1-1.5p,1.5)$.
Put $s_x=(1+\exp(-a_x))^{-1}$ and $v_x=s_x(1-s_x)$ for $F$,
or $s_x=1/2$ and $v_x=0$ for $G$. Then
\[
 U_{xy}=-(s_x-y)a'_x d(t+a_x d)+\tfrac12 v_x(a'_x)^2d^2 .
\]
The first terms for $00,01$ sum to at most
$-(15/32)(1.125\cdot3.5-1.5)$ since $s_0\ge1/2$ and $d$ is larger
for $00$. Those for $10,11$ sum to a nonpositive number. All four
second terms total at most $7/8$. Hence $\sum_g U_g\le-1/4$.
Weighting each pair by $2/(16r-1)$ and passing to a Riemann sum gives
\[
 \limsup_{r\to\infty} r^2(J_{\mathrm A}-J_{\mathrm{pair,A}})
 \le-\frac1{2048}\int_0^1(1+v)^{-2}\,dv=-\frac1{4096}.
\]
\end{proof}

\smallhead{Reproducible check.}
The synthetic scripts in the \textit{zpair} directory, \textit{pairs.py} and \textit{feedback.py}, use Python and
NumPy for every power of two from $1$ through $8192$. The first checks
the two words and finite differences on short streams. The second
packs and decodes the auxiliary bits and checks the carry invariant.
At $R_*=8192$ the maximum absolute discrepancies over the two words
were as follows.
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
Rule & Loss & Directional derivative\\
\midrule
Midpoint & $1.005\cdot10^{-6}$ & $1.053\cdot10^{-6}$\\
Input means & $1.053\cdot10^{-6}$ & $1.053\cdot10^{-6}$\\
Exact pair means & $3.209\cdot10^{-11}$ & $3.169\cdot10^{-11}$\\
Independent byte & $5.673\cdot10^{-9}$ & $4.156\cdot10^{-9}$\\
One-bit feedback & $5.912\cdot10^{-11}$ & $3.759\cdot10^{-11}$\\
Eight-bit feedback & $3.222\cdot10^{-11}$ & $3.183\cdot10^{-11}$\\
\bottomrule
\end{tabular}
\end{center}
To vary occupancies the second script also samples a new uniform
Bernoulli probability per eight positions with generator seed
$77431+R_*$. Across all three inputs and all resolutions the largest
one-bit errors multiplied by $R_*^2$ were $0.02842$ for loss and
$0.02339$ for its derivative. These examples isolate the order
statistic. They establish no saving against a lossless code for the
raw symbols and impose no lower bound on other archives of equal size.

\section{Training on mapped mathematical text}\label{sec:text}

The second study asks whether the cheaper positive rule preserves a small trainable objective on nonstationary data. We use layout-preserving text extractions from 18 public mathematical manuscripts in the \href{https://github.com/openai/math}{OpenAI mathematics repository}. The manifest pins a commit and file hashes. Split by manuscript, ten for fit, three for development and five for test. This is a previously used split. The topics and even series of several documents overlap. Counts of training, development and test transitions are $1\,531\,562$, $1\,643\,708$ and $3\,643\,601$. We collapse whitespace and map each character to one of eight classes, separating spaces, lower case, upper case, digits, selected punctuation, grouping marks, operators and a residual class. Predict the next class. No prediction crosses a document boundary.

For input $x$ and causal counts $H_c$ including the current input, put
\[
 p_c=\frac{H_c e^{P_{xc}}}{\sum_d H_d e^{P_{xd}}},\qquad
 r=\tanh(B_{x,:}^{\T}+3Cp),\qquad
 \mathrm{logits}=U_{x,:}^{\T}+Wr .
\]
All five matrices are $8\times8$. This is one step on a categorical lookup with eight fresh channels and a skip connection to the logits. We fit the 320 parameters by 40 deterministic full-batch Adam steps of size $0.075$ on cross entropy in nats plus $10^{-5}\|\theta\|_2^2/2$. We use standard moments $(0.9,0.999)$, denominator offset $10^{-8}$, Gaussian initialization of standard deviation $0.25$ and seeds 707 and 913. The fits are unprojected. We compare objectives directly, without selecting theorem constants for these models. On a 64-row synthetic check all 320 analytic gradient coordinates agreed with central differences within $1.34\cdot10^{-10}$.

\smallhead{Controls and metrics.}
The first experiment uses independent rounding of $\mu_{gc}$ divided by actual bin length to the grid of denominator 255. We refer to this as the pair rule. End gives every tag the whole bin. Middle uses the midpoint between the current input alone and the full bin. Refined chooses the finest of $1,2,\ldots,256$ subdivisions in powers of two whose middle record fits the pair budget. Counts use unsigned 32-bit integers. Each occupied pair adds eight bytes for the pair rule. Tables and extra entries are jointly compressed by zlib level 9. We charge a layout byte and document lengths.

Uniform subsampling stores an input and response in one byte plus eight rounded normalized prefix frequencies per retained example at the same budget. Two further controls store a count and eight single-precision mean normalized prefix frequencies for each transition, globally or per document. These can fit this one-layer objective and need not support a second layer. The best tested lossless record costs 193,840 bytes, from LZMA on the byte stream. Direct three-bit packing costs 574,380 bytes. We count mapped symbols only.

Before fitting we fixed eight Gaussian parameter vectors with standard deviation one and seed 7119. We measure the largest absolute objective discrepancy in bits per transition and Euclidean gradient discrepancy in nats over this panel, excluding regularization. The additional gradient comparison uses the two complete-data fits. All reported predictive evaluations use the original full prefixes. The two test scores for each method are averaged, each weighting documents by transition count.

\begin{table}[ht]
\centering\small
\caption{Compressed training on mapped text. $R_*$ labels the pair budget for refined and uniform rows. Refined actually uses 4, 16 and 128 subdivisions. The two error columns refer to the fixed eight readers. Smaller is better. End and Middle have the same storage and row costs at each resolution.}\label{tab:train}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Method & $R_*$ & Bytes & Rows per step & Loss error & Grad. error & Test bits\\
\midrule
Pair & 1 & 21,207 & 4,141 & .001833 & .008610 & 1.106352\\
End & 1 & 6,923 & 4,141 & .04862 & .08875 & 1.106076\\
Middle & 1 & 6,923 & 4,141 & .02883 & .05526 & 1.106070\\
Refined & 1 & 18,253 & 11,828 & .004855 & .009543 & 1.106392\\
Uniform & 1 & 21,199 & 2,351 & .07227 & .05428 & 1.126706\\
\midrule
Pair & 4 & 59,892 & 11,828 & .001131 & .003488 & 1.106387\\
End & 4 & 18,253 & 11,828 & .006841 & .01577 & 1.106370\\
Middle & 4 & 18,253 & 11,828 & .004855 & .009543 & 1.106392\\
Refined & 4 & 44,353 & 31,478 & .0001247 & .0007511 & 1.106387\\
Uniform & 4 & 59,890 & 6,650 & .1019 & .1137 & 1.117208\\
\midrule
Pair & 16 & 157,779 & 31,478 & .0002085 & .0005190 & 1.106389\\
End & 16 & 44,353 & 31,478 & .0007349 & .003121 & 1.106372\\
Middle & 16 & 44,353 & 31,478 & .0001247 & .0007511 & 1.106387\\
Refined & 16 & 149,301 & 115,748 & .00002854 & .00007260 & 1.106387\\
Uniform & 16 & 157,774 & 17,526 & .01780 & .04215 & 1.110940\\
\midrule
Global & & 2,089 & 63 & .009636 & .1477 & 1.106402\\
Document & & 19,364 & 619 & .004727 & .07268 & 1.106395\\
Full & & 193,840 & 1,531,562 & 0 & 0 & 1.106388\\
Bigram & & & & & & 1.101648\\
\bottomrule
\end{tabular}
\end{table}

\smallhead{Which comparison wins?}
The byte-rounded pair rule has smaller panel gradient error than End and Middle at the same row count at all three resolutions. At $R_*=1$ the pair rule uses about $1/370$ of the full rows per step, with test scores within $4.27\cdot10^{-5}$ bits of the seed-matched full fits. The refined control has smaller gradient error at the full fits, $0.000163$ versus $0.000741$, even there. At the two larger budgets the refined control wins on both panel metrics. Keeping exact conditional means at $R_*=16$ reduces the pair gradient error to $0.000163$, still above $0.0000726$ for refined. Global means yield similar test scores despite large panel errors. The smoothed bigram predictor using training counts plus $1/2$ per cell beats every neural fit on the test set. This task supports small differences in objective fidelity and exposes a weak predictive benchmark. Wall times in the replication tables are diagnostic CPU measurements on a shared machine.

\subsection{Exploratory rounding comparison}

After the first results we tested the feedback rule of Theorem~\ref{thm:feedback} on the same readers and full fits. The new grid runs from the mandatory current-symbol contribution to the actual total for each source. The control rounds independently on that same grid. We packed $b=1,2,4,8$ bits per entry and used subdivisions $1,4,16,64$. No new models were trained. The follow-up was specified after the original results, and the panel is reused.

\begin{table}[ht]
\centering\small
\caption{Panel gradient discrepancies for the follow-up. Within each cell the independent error is followed by the feedback error. Additional columns give storage for one-bit feedback and the error of its refined middle control at the same byte budget.}\label{tab:feedback}
\setlength{\tabcolsep}{2.55pt}\begin{tabular}{@{}rllllrr@{}}
\toprule
$R_*$ & 1 bit & 2 bits & 4 bits & 8 bits & 1-bit bytes & Refined\\
\midrule
1 & .531 / .531 & .109 / .109 & .0219 / .0219 & .00824 / .00824 & 10,114 & .0553\\
4 & .0478 / .0263 & .00790 / .00733 & .00183 / .000787 & .00115 / .00117 & 28,344 & .00954\\
16 & .00643 / .00451 & .00215 / .000511 & .000310 / .000127 & .000172 / .000161 & 73,089 & .000386\\
64 & .000799 / .000132 & .000224 / .0000398 & .0000338 / .0000160 & .0000191 / .0000190 & 171,133 & .0000726\\
\bottomrule
\end{tabular}
\end{table}

Feedback reduces panel gradient error for 11 of the 12 settings with multiple bins per epoch. At one bin the residual resets before it can help. Lower error can cost extra compressed bytes because the rounding pattern changes. At 64 bins the two-bit feedback record beats the finest available middle control in panel gradient discrepancy, but costs 227,015 bytes, more than the best lossless stream. No one-bit record beats its refined control on this metric. The order guarantee alone therefore gives little guidance for choosing a byte budget on this corpus.

A count table has $ms$ entries per bin. Dense one-bit feedback can add $m^2s$ bits. If the measured number of affordable count-only subdivisions is $\kappa R_*$, the two worst-case error scales are $C_1/(\kappa R_*)$ and $C_2/R_*^2$. Comparing the bounds suggests a crossover near $R_*=\kappa C_2/C_1$. Neither the constants nor $\kappa$ are universal, and upper bounds alone cannot predict a winner. At $R_*=64$ the one-bit record still fits below the lossless size, while the two-bit record exceeds it. The follow-up has a different goal from Theorem~\ref{thm:main}. Using $R_*$ of order $\eps^{-1/2}$ in the positive guarantee already requires many more subdivisions than the stretched-exponential precision dependence of the forest construction.


\begin{thebibliography}{99}\small
\bibitem{boker} J. B\"oker, R. Levie, N. Huang, S. Villar and C. Morris.
Fine-grained expressivity of graph neural networks. \arx{2306.03698}.
\bibitem{tome} D. Bolya et al. Token merging. Your ViT but faster. \arx{2210.09461}.
\bibitem{bruned} Y. Bruned, C. Curry and K. Ebrahimi-Fard. Quasi-shuffle algebras and renormalisation of rough differential equations. \arx{1801.02964}.
\bibitem{chen} J. Y. Chen, Y. Feng, P. Indyk, M. Kapralov, E. Kochetkova and B. Prokhorov.
Towards tight bounds for streaming attention. \arx{2606.07205}.
\bibitem{decks} J. Chrisnata, H. M. Kiah, S. R. Karingula, A. Vardy, E. Yaakobi and H. Yao.
\href{https://doi.org/10.3934/amc.2021032}{On the number of distinct $k$-decks. Enumeration and bounds}. Advances in Mathematics of Communications.
\bibitem{flp} E. Ferrucci, O. Perr\'ee and T. Lyons.
Concise $(\eps,r)$-representations of a path. \arx{2607.26281}, Theorem 1.5.
\bibitem{sketch} R. Gribonval et al. Sketching datasets for large-scale learning. \arx{2008.01839}.
\bibitem{hanson} J. Hanson and M. Raginsky. Rademacher complexity of neural ODEs via Chen--Fliess series. \arx{2401.16655}.
\bibitem{haviv} A. Haviv, O. Ram, O. Press, P. Izsak and O. Levy.
Transformer language models without positional encodings still learn positional information. \arx{2203.16634}.
\bibitem{liberty} E. Liberty, A. Andoni and E. Kleiner. Nearly optimal attention coresets. \arx{2605.05602}.
\bibitem{dilm} A. Maekawa, S. Kosugi, K. Funakoshi and M. Okumura. DiLM. Distilling dataset into language model for text-level dataset distillation. \arx{2404.00264}.
\bibitem{manchon} D. Manchon. Arborified multiple zeta values. \arx{1603.01498}.
\bibitem{rough} F. Moreno-Pino et al. Rough transformers. Lightweight and continuous time series modelling through signature patching. \arx{2405.20799}.
\bibitem{morrill} J. Morrill, C. Salvi, P. Kidger and J. Foster.
\href{https://proceedings.mlr.press/v139/morrill21b.html}{Neural rough differential equations for long time series}. ICML, 2021.
\bibitem{nowak} F. Nowak, R. Cotterell and R. Boumasmoud. A compositional theory of causally masked transformers. \arx{2607.26988}.
\bibitem{causal} K. Tyagi. \emph{Choosing a causal network after the stream}. Companion manuscript, 1 January 2027.
\bibitem{depth} K. Tyagi. \emph{When depth changes the cost of data}. Companion manuscript, 1 January 2027.
\bibitem{walker} B. Walker et al. \href{https://proceedings.mlr.press/v235/walker24a.html}{Log neural controlled differential equations. The Lie brackets make a difference}. ICML, 2024.
\end{thebibliography}
\end{document}